\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage[]{mathpazo}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=0.85in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{amssymb}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{21A6}{\ensuremath{\mapsto}}
\DeclareUnicodeCharacter{2229}{\ensuremath{\cap}}
\DeclareUnicodeCharacter{222A}{\ensuremath{\cup}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2286}{\ensuremath{\subseteq}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\ne}}
\DeclareUnicodeCharacter{00D7}{\ensuremath{\times}}
\DeclareUnicodeCharacter{00B7}{\ensuremath{\cdot}}
\DeclareUnicodeCharacter{220E}{\ensuremath{\blacksquare}}
\DeclareUnicodeCharacter{2032}{\ensuremath{\prime}}
\DeclareUnicodeCharacter{2216}{\ensuremath{\setminus}}
\usepackage{courier}
\usepackage{url}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Redundancy of Binary Linear Codes with Prescribed Repeated-Block Subspaces},
  pdfauthor={HO PONG SHAU (Independent Researcher) \textbar{} ORCID: 0009-0004-1137-3205},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Redundancy of Binary Linear Codes with Prescribed Repeated-Block
Subspaces}
\author{HO PONG SHAU (Independent Researcher) \textbar{} ORCID:
0009-0004-1137-3205}
\date{27 December 2026}

\newtheorem{theorem}{Theorem}
\begin{document}
\maketitle

Preprint manuscript. Independent peer review has not yet taken place.
AI-assisted research and preparation are disclosed below.

\subsection{Abstract}\label{abstract}

We determine the optimal redundancy of binary linear codes containing
specified disjoint block indicators at minimum distance at least three
(all block sizes at least three) and four (all block sizes at least
four). For distance four, odd blocks preclude containment of the
parity-check columns in an affine hyperplane avoiding zero. A prescribed
zero-sum partition of the classical five-coset cap, generalized to
arbitrary balanced unions of 20-point tiles, gives the matching upper
bounds, with three near-capacity exceptions per dyadic interval and a
finite list of small cases. We also treat the maximal possible
repeated-diagonal intersection for twofold and threefold blocks, and
state exact redundancy penalties relative to unconstrained codes. The
distance-three formula is equivalent to a classical graph-labelling
result (1996). The even-block distance-four upper bound follows from the
classical zero-sum partition theorem, and the tripled-block construction
reduces to classical partial line spreads; neither is presented as a new
general partition or spread theorem. The candidate contribution is the
odd-block prescribed cap-partition construction and its precise
redundancy consequences. This supplies the optimal-dimension component
at distances three and four of a problem posed by Kim (2026), not a
classification of all attaining codes or a result for higher distances.
For example, at length 17 the prescribed sizes (4,4,4,5) require six
check bits, whereas (5,5,7) requires seven. No exhaustive priority
search or independent scholarly review has been completed.

Keywords: binary linear codes; redundancy; sum-free sets; zero-sum
partitions; partial spreads.

2020 Mathematics Subject Classification: 94B05 (primary); 94B65, 51E22,
05B25 (secondary).

\subsection{1. Framework}\label{framework}

Let F=GF(2). Partition n coordinates into disjoint nonempty sets
I\_1,\ldots,I\_m of sizes s\_1,\ldots,s\_m. Let D be the span of their
indicator vectors. For uniform s this is the s-fold diagonal after a
coordinate permutation. For a binary linear code C, write r=n-dim C. For
the zero code interpret d\textgreater=d0 as absence of a nonzero word of
weight below d0. All redundancies below refer to fixed total length, not
appended transmitted bits at fixed message dimension.

If H is a parity-check matrix, d(C)\textgreater=3 exactly when its
columns are distinct and nonzero; d(C)\textgreater=4 additionally
requires that no two distinct columns sum to a third. In the latter case
the set of columns is a sum-free subset of F\^{}r. The condition D⊆C
means that the columns in each prescribed block have zero sum.
Conversely such a partition constructs a code. Whenever an upper
construction uses the number of rows given by a lower bound, those rows
must have full rank: otherwise identify the column span with a smaller
binary space and contradict the bound. For general upper bounds one must
measure the actual rank, not merely count rows.

The sum-free parity-check criterion is classical (Clark--Pedersen
\cite{ClarkPedersen1992}, Proposition 2.1; see also Czerwinski--Pott
\cite{CzerwinskiPott2024}, Proposition 4.1). Our prescribed-block
optimization concerns target distances three and four; distance at least
five also forbids zero sums of four distinct columns. No general
distance-five optimum is claimed.

For arbitrary binary linear codes without a coherence restriction, the
optimum redundancy is ceil(log2(n+1)) at distance \textgreater=3 and
1+ceil(log2 n) at distance \textgreater=4 (for the lengths considered
here). The former follows from nonzero distinct columns. For the latter,
fix a column a; projection modulo \(\langle a\rangle\) is injective on
the column set, giving n\textless=2\^{}(r-1), and an affine hyperplane
not containing zero provides any number of columns up to that capacity.
This is a baseline, not a new result.

\subsection{2. Distance three: arbitrary prescribed
blocks}\label{distance-three-arbitrary-prescribed-blocks}

\begin{theorem}\label{thm:1}
Suppose every s\_i\textgreater=3. Put
r0=ceil(log2(n+1)) and L=2\^{}r0-1-n.~The minimum redundancy for
d\textgreater=3 and D⊆C is r0+1 if L=1 or 2, and r0 otherwise.
\end{theorem}

\emph{Proof.} All nonzero vectors in F\^{}r have zero sum for
r\textgreater=2. Since the selected columns sum to zero, the omitted
nonzero vectors must also sum to zero. A set of one or two distinct
nonzero vectors cannot. If L=0 or L\textgreater=3, Tannenbaum's
prescribed zero-sum partition theorem \cite{Tannenbaum1983} gives a
partition of the 2\^{}r0-1 nonzero vectors into the requested sizes and,
when necessary, a remainder of size L. Omitting the remainder provides
the desired columns. For L=1 or 2 repeat in dimension r0+1; the new
remainder has size at least five. This proves the formula. ∎

This theorem is an explicit corollary of \cite{Tannenbaum1983}, not a
claim of a novel zero-sum partition theorem. The same nonzero-element
partition theorem was independently established by Caccetta--Jia and
Egawa; see \cite{Egawa1997,CaccettaJia1997,CichaczSuchan2023} and the
statement of Theorem 6.29 in \cite{MuyesserPokrovskiy2025}. For s=3,
lengths 6,30,126,\ldots{} give infinitely many counterexamples to
unqualified no-loss statements. For uniform s\textgreater=3 the target
diagonal intersection is the full diagonal. The case s=2 requires the
even-weight half rather than the full diagonal and is covered for
d\textgreater=3 by Kim \cite{Kim2026}.

\textbf{Closer prior art and exact equivalence.} Caccetta and Jia {[}15,
Lemmas 2.3--2.4 and Theorem 1{]} already treat the relevant
prescribed-size zero-sum sets and the optimal binary labelling of graphs
whose components each have at least three vertices. Apply their result
to a disjoint union of stars of orders s\_i. Assign nonzero binary
vectors to edges; the induced vertex label is the sum of incident edge
labels, and positivity means all vertex labels are distinct and nonzero.
In each component the vertex-label sum vanishes because every edge
occurs twice. Conversely, given disjoint zero-sum blocks of distinct
nonzero vectors, designate one point of each block as its star centre
and label each leaf edge by that leaf's vector. The induced centre label
is precisely the designated vector. Thus the labelling problem on these
stars and the prescribed parity-check column problem are equivalent in
both directions, with identical ambient dimension. Their full-group
partition lemma reduces part sizes at least three to sizes 3, 4, 5 by
repeatedly subtracting three; the omitted remainder may be treated as
another part unless it is empty. Writing k=ceil(log2 n), the exceptional
lengths in their optimal-dimension formula are 2\^{}k, 2\^{}k-2,
2\^{}k-3. At n=2\^{}k the ordinary nonzero-column bound already requires
k+1, and the remainder at that dimension has size
2\^{}k-1\textgreater=3. Otherwise r0=k, so the latter two cases are
exactly L=1,2. Theorem 1 therefore does not constitute a new
optimal-dimension result. We retain the coding formulation as background
for the distance-four restricted-cap problem. The attribution rests on
the journal-hosted text; its original typeset proof has not been
independently reviewed.

\subsection{3. Distance four: arbitrary even prescribed
blocks}\label{distance-four-arbitrary-even-prescribed-blocks}

\begin{theorem}\label{thm:2}
If each s\_i is even and at least four, put
k=ceil(log2 n). The optimal redundancy is k+1+{[}n=2\^{}k-2{]}, where
brackets denote an indicator.
\end{theorem}

\emph{Proof.} The unrestricted lower bound gives r\textgreater=k+1. At
r=k+1, the projection modulo one column is injective. When n=2\^{}k-2
its image omits exactly two vectors from F\^{}k. The sum of the image
cannot be zero, since the sum of the full space is zero and the two
omitted vectors are distinct. But the selected columns have sum zero,
contradiction. This argument applies whenever the all-ones word lies in
C, even outside the present block-size hypothesis.

For the upper bound choose K=k except in the exceptional case, when
K=k+1. Partition F\^{}K into parallel affine 2-flats (quartets). Append
a remainder part of size 2\^{}K-n if it is nonzero; this size is even
and at least four. The number of requested parts of size 2 modulo 4 is
even. For each pair of those parts use three quartets, splitting them
respectively into pairs of differences a,b,a+b for a basis a,b of the
common 2-space. One pair from each quartet forms a zero-sum 6-set; the
complementary pairs form a second. Assign one 6-set to each part and
then fill all remaining demands using whole quartets. The size budget is
exact, so this constructs a zero-sum partition. Omit the remainder and
lift each selected v to (1,v). These columns form a sum-free set and all
prescribed even blocks sum to zero. ∎

The upper bound can alternatively be derived from \cite{Tannenbaum1983}:
decrease one requested even part by one, partition the nonzero vectors
by the resulting sizes (all at least three), then add zero to the
decreased part; the elementary construction is included for
reproducibility. The formula gives the precise cost of an imposed
structure; it does not improve unrestricted codes. In the alternative
proof, include the nonzero remainder as another requested part before
reducing one selected even part by one. The reduced part has size at
least three, and the resulting sizes sum to 2\^{}K-1. Tannenbaum's
theorem therefore applies; adjoining zero restores the full-space even
partition. The lifting step and the elementary projection obstruction
then give the stated redundancy. We classify this as a coding
consequence of established partition theory, not an original general
zero-sum partition theorem.

\subsection{4. Doubled and tripled diagonal maximum
intersections}\label{doubled-and-tripled-diagonal-maximum-intersections}

For s=2 or 3, distance \textgreater=4 forbids a single repeated block,
so the pullback of C∩D must have minimum weight \textgreater=2. Its
dimension is at most m-1, attained only by the even-weight subspace
E\_m. Indeed a codimension-one subspace with no unit vectors has
defining functional nonzero on all unit vectors, hence equal to their
sum. The condition of attaining E\_m is equivalent to every block
syndrome being a common nonzero vector t.

\begin{theorem}\label{thm:3}
For doubled blocks the optimum is the unrestricted
redundancy 1+ceil(log2(2m)). For tripled blocks, n=3m and k=ceil(log2
n), the optimum is k+1+{[}n=2\^{}k-2{]}.
\end{theorem}

\emph{Proof for s=2.} Set r=1+ceil(log2(2m)). In F\^{}r choose distinct
x in F\^{}(r-2) for m blocks. Use the pairs (1,0,x),(1,1,x); each has
sum t=(0,1,0), and the union is sum-free. The unrestricted lower bound
establishes optimality.

\emph{Proof for s=3.} Project all columns modulo \(\langle t\rangle\).
No column equals t, since the other two columns in its block would
coincide. No two columns differ by t, since if a is in a triple with b,c
then a+t=b+c cannot itself be a column. Thus the images are nonzero and
distinct, and each triple is precisely the nonzero part of a
2-dimensional subspace. Consequently the projected blocks are a partial
line spread of F\^{}(r-1). Conversely any such partial spread lifts by
x↦(1,x), providing common triple syndrome t=(1,0).

The classical maximum number of disjoint 2-spaces in dimension K is
(2\^{}K-1)/3 for even K and (2\^{}K-5)/3 for odd K\textgreater=3
\cite{Beutelspacher1975,HonoldKiermaierKurz2018}. For the
odd-dimensional formula see specifically Honold--Kiermaier--Kurz
\cite{HonoldKiermaierKurz2018}, Corollary 1 (p.~8 of the revised author
manuscript). Beutelspacher \cite{Beutelspacher1975} also published a
correction in Math. Z. 147, 303 (1976),
\url{https://doi.org/10.1007/BF01214089}; the formula used here is
independently established by the elementary argument below and does not
depend on any unverified statement of the original article. For
completeness, counting gives the even upper bound; in the odd case a
packing leaving only one nonzero vector is impossible because every
triple sums to zero and so does the full space. Construct recursively:
for K\textgreater=4 write F\^{}2×W, choose invertible A with I+A
invertible on W, and use (01,w),(10,Aw),(11,w+Aw) for every w. These
triples partition all vectors outside W; recurse inside W, starting with
dimensions two and three, each with one triple. An appropriate A exists
by direct sums of companion blocks for t²+t+1 and t³+t+1. Substituting
K=r-1 yields the stated formula. ∎

\textbf{Normal form.} Given the partial spread point set P, every
possible lift, after fixing a complement of \(\langle t\rangle\), has
columns (f(x),x), with the necessary and sufficient equations
f(x)+f(y)+f(x+y)=1 whenever x,y,x+y∈P and x≠y. Equivalently g=f+1 obeys
homogeneous linear equations. This describes all matrices with the
specified block structure up to a choice of coordinates for t and its
complement; it is not a count of inequivalent codes. For every nonempty
partial spread and every admissible label function, the actual check
rank is 1+dim(span P), irrespective of the chosen labels. Indeed the sum
of the three lifted columns in any prescribed triple is t=(1,0), so t
lies in the column span L. Projection of L onto the quotient has image
span P and kernel exactly \(\langle t\rangle\). Rank-nullity gives the
stated identity. In particular the ambient check-row count is attained
if and only if P spans the entire quotient; nonminimal row budgets need
only a projected-span check. This is a direct linear-algebra
clarification of the existing normal form, not an additional priority
claim.

\subsection{5. Complete distance-four classification with an odd
block}\label{complete-distance-four-classification-with-an-odd-block}

\begin{theorem}\label{thm:4}
Assume all prescribed sizes are at least four and at
least one is odd. Let n be their total, k=ceil(log2(n/5)), N=2\^{}k,
M=5N, and L=k+4. For n\textgreater20, r\emph{=L+1 if n belongs to
\{M-1,M-2,M-3\}, and r}=L otherwise. For n\textless=20, r\emph{=L+1 if n
belongs to \{7,10,18,19\} or the sorted prescribed sizes equal (5,5,7);
otherwise r}=L.
\end{theorem}

The odd zero-sum block forbids an affine hyperplane avoiding zero, since
a functional equal to one on its points would have odd sum. For the
primary lower-bound proof use Appendix E (the classical
shortest-odd-circuit bound, with an explicit coordinate proof), followed
by Appendix D B--C for the near-capacity cases and Appendix A for n=17.
For the remaining small exceptions n=7 and n=10, use the small-case
arguments below. Neither Kneser addition nor the specialized periodicity
theorem is required on this route. We retain the older periodicity
argument below as an alternative for comparison and attribution.

\textbf{Lemma (small-dimensional quotient).} In dimension four a maximal
nonaffine sum-free set is, up to a linear coordinate change, the
five-point circuit B=\{b1,\ldots,b5\}=\{1,2,4,8,15\}. In dimension five
a maximal nonaffine sum-free set is either a ten-point periodic set or a
nine-point aperiodic set.

\emph{Proof.} A set not contained in an affine hyperplane avoiding zero
has an odd linear dependence (otherwise the assignment of value one to
each column extends to a linear functional on the span). A minimal odd
dependence has no proper dependent subset, since removing a proper even
dependence leaves a smaller odd one. The cap condition forbids
dependence sizes one and three. In dimensions four and five the odd
circuit therefore has size five. Its four-dimensional span V has
precisely five singles and ten distinct pair sums as its nonzero points.
No pair sum can be added to the cap. This proves the dimension-four
claim. In dimension five there is one outside coset. In a maximal cap
this coset is nonempty; translate its label set within V to include
zero. Its other labels are pairs bi+bj. A pairwise difference cannot be
a single bi, so any two pairs intersect (disjoint pairs sum to the
remaining single). A maximal intersecting family of two-subsets of five
indices is either a full four-edge star or a three-edge triangle: take
two intersecting edges ab,ac; any edge avoiding a must be bc, and in
that case all other edges are among these three. Thus the outside coset
has five or four points. In the star case the five labels form a
translate of B, so the entire cap is B union (B+v) for a v outside V,
and is periodic. In the triangle case the size is nine, which forbids
nonzero translation periods because every orbit of a nonzero translation
has size two. This proves the lemma. ∎

\emph{Dense lower bound.} Use the classical theorem of Davydov--Tombak
{[}3, Theorem 1 and its complete-cap extension; 6,8,11{]}: a maximal
sum-free set in binary dimension d\textgreater=4 with size greater than
2\^{}(d-2)+1 has a nonzero translation period (the projective dimension
is d-1). Enlarge any proposed nonaffine column set S to an
inclusion-maximal sum-free set T in \(\mathbb F_2^{r}\), and divide by
its entire period subgroup P. The quotient Q is an aperiodic maximal
sum-free set, with unchanged density; a larger sum-free quotient would
lift to a larger T, and any nontrivial quotient period would lift to a
new period of T. It is nonaffine, since an affine functional on Q would
pull back to S. By the odd-circuit argument in the lemma, its dimension
d is at least four. If d=4 the lemma gives \textbar Q\textbar=5, density
5/16. For d\textgreater=5, the periodicity theorem and aperiodicity
imply density \textless=1/4+2\^{}(-d)\textless=9/32. This proves the
classical bound \textbar S\textbar\textless=5\emph{2\^{}(r-4) and hence
r\textgreater=L; the bound itself is not a new result. It also shows
that whenever \textbar S\textbar/2\^{}r\textgreater9/32, the maximal
extension T must be the full five-coset cap of size 5}2\^{}(r-4).

For r=k+4 and n=M-j, k\textgreater=3 and j=1,2,3, the strict density
inequality holds because 2\^{}(k-1)\textgreater j. The five full cosets
of the k-dimensional period space each have zero sum (k\textgreater=2),
and S has zero sum. The j omitted distinct points would have zero sum,
impossible for j\textless=3 in a sum-free set. Thus r\textgreater=L+1,
with equality from the construction below. At n=19 and r=6 the same
argument holds. At n=18 and r=6 the density is exactly 9/32, so d=4 or
d=5. For d=4, the extension has 20 points and the omitted two cannot
have zero sum. For d=5, the aperiodic quotient has nine points by the
lemma, so T=S has 18 points in nine two-element cosets. Their sum is the
nonzero period because nine is odd, again impossible. Both lengths
therefore need rank seven. This argument uses the classical periodicity
theorem as its sole non-elementary dense-cap input; it does not claim a
new bound on arbitrary caps.

\textbf{Primary elementary lower-bound proof.} The odd block forces a
nonaffine cap, hence rank at least four. Appendix E gives the classical
density bound 5/16 and the existence of a five-circuit at density
greater than 1/4. The latter is the sole output of Appendix D A used by
Appendix D B--C. These sections then give the near-capacity
obstructions; their proof uses only fiber geometry and elementary linear
algebra. Appendix D A (Kneser) and the preceding periodicity proof are
optional alternate routes. The n=17 exception and remaining small cases
require the separate arguments explicitly indicated in this section. The
upper construction is unchanged. No new classification or priority is
claimed.

\subsection{General full-cap partition lemma and balanced-tile
extension}\label{general-full-cap-partition-lemma-and-balanced-tile-extension}

\textbf{Proposition (balanced tiles).} Let B=(1,2,4,8,15) in
\(\mathbb F_2^{4}\), let W be any binary vector space of dimension
k\textgreater=2, and fix a common two-dimensional subspace V of W. For
each j=1,\ldots,T choose five cosets t\_\{j,i\}+V of V in W
(i=1,\ldots,5) such that (i) for each i these cosets are disjoint over
j, and (ii) sum\_i t\_\{j,i\} belongs to V for each j. Put

\[S=\bigcup_{j=1}^T\bigcup_{i=1}^5\{b_i\}\times(t_{j,i}+V).\]

Every prescribed partition of 20T into sizes \textgreater=4 is realized
by zero-sum subsets of S. This strengthens the full-cap construction to
arbitrary numbers of balanced tiles (not necessarily a power of two) and
arbitrary disjoint cosets satisfying the balance condition. No claim is
made for all subsets of a five-coset cap. The binary cap itself is
classical: B has one nontrivial dependence, of size five, so S is
sum-free. Bruen--Haddad--Wehlau \cite{BruenHaddadWehlau1998}, Corollary
3.6 and Proposition 4.1 with the ensuing discussion (pp.~282--283),
establish the extremal nonaffine bound and its decomposition into five
equal tangent sections. In the product coordinates these sections are
the five period cosets. Neither the cap nor that equal-size partition is
claimed as new here; the candidate contribution concerns prescribed
mixed-size zero-sum partitions and the stated balanced-tile extension.
The construction below gives an explicit mixed-size partition.

\emph{Proof.} Identify V with the binary labels 0,1,2,3 using a fixed
basis. Adjust the fifth representative of each tile within V so that the
five representatives sum to zero exactly. In the unshifted model B x V
encode a point as 4b+x. Each zero-sum subset of that tile has fiber
parities either all even or all odd, because the only nonzero relation
among the five b\_i is their sum. Thus translating the five fibers by
the normalized representatives preserves every such subset's sum. Pure
quartets (a full coset in one fiber) admit a splitting into two pairs
with any desired nonzero difference in V.

Put N=4T. Reduce each prescribed size s to b=4+((s-4) mod 4) and reserve
(s-b)/4 quartets for padding. Let m be the number of odd base blocks, q
the number of those of size 7, h the number of size 6, and f the total
quartet demand, including padding. Then m is even,
0\textless=q\textless=m, 5m+2q+6h+4f=5N, and q+h=m/2 mod 2. In
particular m\textless=N. If m=0 the congruence forces h even; partition
the tiles into pure quartets and use three quartets for each pair of
six-blocks, splitting them into pairs of differences 1,2,3, one pair of
each per six-block. This uses exactly the required number of points. The
remaining quartets are base-4 blocks and padding.

For the odd-containing case use the following reservation rules, with
a,q0,h0 counting reserved odd, seven and six blocks and mu the number of
residual mixed quartets. A mixed quartet comprises two pairs in distinct
fibers with the same nonzero difference.

\begin{itemize}
\tightlist
\item
  m=0 mod4, h even: no tile (a=q0=h0=mu=0).
\item
  m=2 mod4, h even: NORMAL (a=2,q0=1,h0=0,mu=2).
\item
  m=2 mod4, h odd: SPECIAL2 if q=m (a=2,q0=2,h0=1,mu=0), otherwise
  SPECIAL0 (a=2,q0=0,h0=1,mu=1).
\item
  m=0 mod4, h odd: SPECIAL0 then NORMAL if q=1 (a=4,q0=1,h0=1,mu=3),
  otherwise SPECIAL2 then NORMAL (a=4,q0=3,h0=1,mu=2).
\end{itemize}

The three normalized tile partitions are as follows (decimal encoding
4b+x; each parenthesized tuple is a block):

\begin{itemize}
\tightlist
\item
  NORMAL: (4,8,16,32,60); (5,6,7,9,17,33,61); (10,11,18,19);
  (34,35,62,63).
\item
  SPECIAL0: (10,19,61,7,35); (34,63,9,18,6); (11,62,17,8,60,16);
  (4,5,32,33).
\item
  SPECIAL2: (6,7,33,34,61,63); (62,11,19,5,10,32,9);
  (60,4,16,17,18,35,8).
\end{itemize}

Each covers B x V with zero-sum blocks. All their mixed quartets have
pair difference 1. The two-direction NORMAL variant introduced below is
used only in the exceptional resource case. Reserve one or two disjoint
tiles as indicated. The congruence implies q\textgreater=q0,
h\textgreater=h0, q-q0 and h-h0 even, and a\textless=m. The m-a ordinary
five-seeds are a multiple of four and occupy (m-a)/4 further complete
tiles: with zero reserved tiles m\textless=N; with one, m\textless=N-2
by congruence; with two, m\textless=N-4 because h odd and m=0 mod4
excludes m=N. In each ordinary tile use the four packets (x,x,x,Ax,x+Ax)
in the five fibers, x in V, where A permutes 1,2,3 cyclically by
1-\textgreater2-\textgreater3-\textgreater1 and fixes zero. Both A and
I+A are invertible, and the five entries sum to zero. The shifted
packets partition their tile. All residual unreserved tiles yield five
pure quartets each.

Put u=(q-q0)/2 and t=(h-h0)/2. The stated cases ensure 2u\textless=m-a:
for a=2, q0=1 use q odd and m even; for q0=0 use q\textless=m-2; for
q0=2 use q=m; for a=4 and q0=1 use q=1; for q0=3 use q odd and
q\textless=m-1. In the no-tile case q\textless=m suffices. The residual
quartet count is u+f+3t, by the size identity. The ordinary seeds can be
paired within their own tiles (labels 0,1 and 2,3); hence there are at
least u pairs and their first three fiber-point differences are 1.

Take one quartet for each of the u pairs of seeds, mixed first,
splitting into two pairs of difference 1. Append one pair to each seed,
then exchange the original two seed points in one of the first three
fibers not met by that quartet. Such a fiber exists since the quartet
meets at most two fibers. The exchange adds difference 1 to each
enlarged block, cancelling the appended pair sum, and preserves
disjointness. This gives two seven-blocks. Assign f remaining quartets
to the base-4 and padding pool, mixed first. Divide the other quartets
into t triples, at most one mixed quartet in each when
mu\textless=u+f+t. Split each triple into pairs of respective
differences 1,2,3, assigning 1 to the mixed quartet if present. The two
complementary selections of three pairs have zero sum and size six. Pure
quartets admit every required splitting.

To justify the mixed-quartet allocation, mu=0 is immediate. For mu=1,
u+f+3t=(5(N-m)-6)/4\textgreater=1. For mu=2, u+f+3t=2+5j for some
j\textgreater=0: in the one-NORMAL case N-m=2+4j; in the two-tile case
with q0=3, N-m=4+4j. If u+f+t\textless2, then u+f+3t is 0,1 or 3,
impossible. For mu=3, q=1 and u=0; f+3t=3+5j for j\textgreater=0. If
f+t\textless3, the only possibility is (f,t)=(0,1), so m=N-4, q=1, h=3,
f=0. These identities follow by substitution into 5m+2q+6h+4f=5N; they
use N divisible by four, not N a power of two.

\textbf{Uniform resolution of the resource exception.} Use the following
NORMAL variant:

(4,8,16,32,60); (5,6,7,9,17,34,62); (10,11,18,19); (33,35,61,63).

Its two mixed quartets have differences 1 and 2. In the other reserved
tile apply the linear change of labels 1-\textgreater3, 2-\textgreater2,
3-\textgreater1 to SPECIAL0 (zero fixed). Its single mixed quartet now
has difference 3. These independent tile changes are legitimate because
every tile is balanced; they preserve zero sums and sizes after the
fiber shifts. The exceptional three quartets therefore split into two
six-blocks directly, using differences 1,2,3. No further assumption on
ambient dimension, or cross-tile alignment of representatives, is
necessary.

All base sizes are now realized. Allocate the f quartet pool to base-4
targets and the prescribed padding, merging entire zero-sum sets. This
proves the proposition. QED.

\textbf{Full-cap consequence.} For k=2 the cap B x W is one balanced
tile. For k\textgreater=4, take a complement U to V of dimension
k-2\textgreater=2; choose a linear map A\_U on U such that A\_U and
I+A\_U are invertible, using a direct sum of companion matrices for
x\^{}2+x+1 and x\^{}3+x+1 (every integer \textgreater=2 is a sum of twos
and threes). For each u in U use shifts (u,u,u,A\_U u,u+A\_U u). These
sum to zero and exhaust all cosets in each fiber, so the proposition
applies. The invertibility of A\_U and I+A\_U is the classical notion of
a linear complete mapping. For a related whole-group zero-sum partition
problem involving complete mappings, see Cichacz \cite{Cichacz2025},
preprint Theorem 3.3. The restricted five-fiber cap and prescribed mixed
sizes are the target here, not a new complete-mapping theorem. The
companion-matrix proof above is self-contained and does not depend on
\cite{Cichacz2025}. The remaining k=3 case uses the 23 explicit
odd-containing configurations in Appendix C, and the pure-quartet
construction for all-even sizes. Thus every partition of 5*2\^{}k for
k\textgreater=2 into parts \textgreater=4 is realized by a zero-sum
partition of the full cap. The four k=2 certificates provide independent
finite checks.

The need for the stated balance condition cannot simply be dropped from
the extension: in k=3 take one tile with representatives (0,0,0,0,4),
V=\{0,1,2,3\}. Its 20 points still sum to zero and form a cap. But any
odd zero-sum subset must meet all five fibers oddly, so its W-coordinate
sum has nonzero image in W/V. In particular the desired four five-blocks
cannot exist. The independent checker finds no zero-sum five-set among
all 15,504 five-subsets. Also, for k=3 the full cap cannot be decomposed
into two balanced tiles with a common V: in the one-dimensional quotient
each fiber's two coset labels must sum to the nonzero element, so the
sum over the five fibers is nonzero, contradicting balance of both
tiles. This explains why the full-cap dimension-three certificate case
is retained; it does not rule out other constructions.

A focused literature search found no equivalent restricted-cap theorem.
The classical nonzero-group partition theorems
\cite{Tannenbaum1983,MuyesserPokrovskiy2025,Egawa1997,CaccettaJia1997,CichaczSuchan2023,CaccettaJia1996}
are not sufficient to partition a specified subset; Cichacz--Suchan,
Zero-sum partitions of Abelian groups and their applications to magic-
and antimagic-type labelings, Discrete Mathematics \& Theoretical
Computer Science 26:3, article 14 (25 October 2024),
\url{https://doi.org/10.46298/dmtcs.12361}, likewise concerns nonzero
elements of a full abelian group. See Definition 1.3, Theorem 1.8, Lemma
2.1, Theorems 2.2 and 2.4, and Corollary 2.6 \cite{CichaczSuchan2024}.
Complete mappings and regrouping constructions are established
techniques; the cited results do not enforce a prescribed cap. No
exhaustive priority clearance is claimed. Batal--Cichacz
\cite{BatalCichacz2026} studies full-group partitions with equal odd
sizes and fixed-involution compatibility; the swap technique is related
prior work. It is not this prescribed mixed-size cap problem. Both are
pertinent prior-art context, not priority clearance. The balanced-tile
proposition remains a candidate contribution pending expert review.

\subsubsection{Padding and remaining small
cases}\label{padding-and-remaining-small-cases}

For n\textgreater20, if M-n=0 use the full-cap lemma directly; if
M-n\textgreater=4 append one dummy block of that length and delete it
after construction. If M-n is 1,2,3, use capacity 2M and one dummy block
instead. The resulting rank is at most L or L+1, respectively; the
proved lower bounds force equality. This construction is existential and
deterministic once finite tiles are fixed. It does not require a search
at high dimension.

For n=10 the only odd-containing partition is (5,5). If r=5, the first
five-block is a circuit spanning a 4-space V. Its five points and ten
pair sums exhaust the nonzero vectors in V, and the pair sums cannot be
additional columns. Thus all five points of the second block are outside
V. Their images in the one-dimensional quotient are all the same nonzero
vector and cannot sum to zero, a contradiction. For n=7, the seven-block
is a circuit because any proper zero-sum subset and its complement would
have sizes at least four, so r\textgreater=6. The rank-six witness
\{1,2,4,8,16,32,63\} attains this bound. The exceptional 17-point lower
bound is given in Appendix A. The small upper bounds require only the
following five explicit partitions (integers denote binary columns),
together with the already proved full-cap lemma. The five explicit
finite witnesses are given below.

\begin{longtable}[]{@{}rlrl@{}}
\toprule\noalign{}
Length & Block sizes & Rank & Blocks (semicolon separates blocks) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
5 & 5 & 4 & 1,2,4,8,15 \\
9 & 4,5 & 5 & 1,2,4,7; 8,11,13,16,30 \\
17 & 4,4,4,5 & 6 & 1,2,16,19; 4,21,32,49; 35,37,50,52; 8,15,22,38,55 \\
17 & 4,6,7 & 6 & 1,2,16,19; 4,21,32,35,37,55; 8,15,22,38,49,50,52 \\
17 & 5,6,6 & 6 & 1,2,4,8,15; 16,19,32,37,49,55; 21,22,35,38,50,52 \\
\end{longtable}

Each row has distinct nonzero columns, every block has XOR zero, and no
two columns sum to a third; rank can be checked by binary elimination.
Merging whole blocks preserves all these properties. At n=9 the only
other odd-containing partition is (9), obtained by merging. At n=17 all
admissible partitions other than (5,5,7) are coarsenings of the last
three rows. To see this without enumeration, repeatedly split any part
at least eight into 4 and its remainder, both at least four. The
resulting parts are in \{4,5,6,7\}, and at least one is odd. The only
partitions of 17 into those sizes are (4,4,4,5), (4,6,7), (5,6,6), and
(5,5,7). If a refinement ends at (5,5,7), its proper coarsenings are
(5,12), (7,10), and (17), which are also coarsenings of the three
displayed rank-six rows. The exceptional partition itself uses rank
seven. For every remaining admissible small length use the full-cap
lemma with the asserted rank r: for n=7 or 10 use capacity 20; for
11\textless=n\textless=16 or n=20 use capacity 20; for n=18 or 19 and
the exceptional partition at n=17 use capacity 40. In each case the
dummy remainder is zero or at least four. The proved lower bounds force
the stated rank. This covers every admissible small length. Direct
binary XOR, membership and rank checks verify all five displayed
witnesses.

\subsection{6. Exact overhead compared with the unrestricted
optimum}\label{exact-overhead-compared-with-the-unrestricted-optimum}

At distance three the imposed full block indicators cost precisely one
additional check bit at lengths 2\^{}a-2 and 2\^{}a-3
(a=ceil(log2(n+1))), and zero otherwise, by Theorem 1. At distance four,
pure even blocks cost precisely one bit at n=2\^{}a-2 (a=ceil(log2 n)),
zero otherwise, by Theorem 2. With an odd block and n\textgreater20, put
N=2\^{}k as in Theorem 4. Since (5/2)N\textless n\textless=5N, ceil(log2
n) equals k+2 for n\textless=4N and k+3 otherwise. Thus the extra
redundancy relative to 1+ceil(log2 n) is exactly one bit if
n\textless=4N or n belongs to \{5N-3,5N-2,5N-1\}; it is zero otherwise.
In the small cases the same subtraction of the unrestricted bound from
Theorem 4 gives two extra bits only at n=7, one bit at n=10,11..16,18,19
and the partition (5,5,7) at n=17, and zero for all other admissible
cases. In particular, the maximum extra redundancy at distance four for
block sizes \textgreater=4 is two bits, attained only at the single
size-seven block. This is a corollary of the candidate classification,
not a new independent theorem or evidence of a coding advantage. For
uniform repetition s=2,3 the distance-four maximal intersection
condition is instead Theorem 3.

\subsection{7. Scope relative to Kim's Problem
6.31}\label{scope-relative-to-kims-problem-6.31}

For uniform s\textgreater=d at d=3,4, the maximal possible diagonal
intersection is the entire repeated diagonal; coordinate permutation
converts it into the disjoint block-indicator subspace. Theorems 1, 2
and 4 determine its best dimension. For s=2,d=3 the cited Kim result
applies; for s=2,3,d=4 Theorem 3 treats the maximal even-weight
preimage. These cover the optimal-dimension question at d=3 and d=4, not
enumeration/equivalence classification of attaining codes and not
d\textgreater=5. The doubled-block part of Theorem 3 also settles the
no-loss existence question in Problem 6.30 for target distance four:
k\_2(m,2)=m-1 and the redundancy matches the unrestricted distance-four
optimum. It does not classify every attaining code or answer the general
Problem 6.30. The full prescribed mixed-size classification is a
separate generalization. The 1983 theorem is about the entire nonzero
binary group, not the five-coset cap; the classical cap construction
itself is not original. No claim of chronological priority or
practical/quantum advantage.

\textbf{Prior two-block construction and finite self-complementary
optima.} Yu. V. Kosolapov, F. S. Pevnev and M. V. Yagubyants, \emph{On
the construction of self-complementary codes and their application in
the problem of information hiding}, Model. Anal. Inform. Sist. 29(3),
182--198 (2022),
\url{https://doi.org/10.18255/1818-1015-2022-3-182-198}, Proposition 12,
equations (5)--(6) (p.~189), join two self-complementary codes of equal
dimension ell by retaining their separate all-ones rows and
concatenating their remaining generator rows. This already imposes both
prescribed block indicators. The resulting dimension ell+1 cannot exceed
min(s\_1,s\_2)+1 for that particular construction. For (4,4) two even
\cite{Beutelspacher1975,DavydovTombak1989,Tannenbaum1983} inputs attain
the \cite{Reiher2025,Beutelspacher1975,Beutelspacher1975} optimum. For
(5,12) the rank-six witness in Section 5 with block sizes (4,4,4,5)
merges to an
\cite{CzerwinskiPott2024,BruenHaddadWehlau1998,Beutelspacher1975} code,
exceeding the dimension ceiling six of equation (5) alone. This
comparison does not cover their other constructions or establish
priority. Table 9 gives the maximum self-complementary dimensions at
distances at least three and four for lengths 13,14,15 as
(8,7),(9,8),(11,9), respectively, agreeing with the single-block
specializations. We credit these earlier results; the specified
mixed-block exact classification remains a candidate contribution. The
comparison is limited to the cited proposition and table
\cite{Kosolapov2022}.

\subsection{Appendix A. Elementary obstruction at
n=17}\label{appendix-a.-elementary-obstruction-at-n17}

\textbf{Proposition.} A sum-free set S of 17 points in
\(\mathbb F_2^{6}\) with total sum zero cannot contain two disjoint
zero-sum five-sets. Consequently a binary linear code of length 17,
minimum distance at least four, containing the prescribed block
indicators of sizes (5,5,7) needs at least seven check bits.

\textbf{Proof.} Suppose B=\{b1,\ldots,b5\} is the first five-set. Its
only nonempty zero-sum subset is itself, since a proper subset or its
complement would contain at most two elements (and the cap condition
also excludes triples). Thus B spans a 4-space V. Every nonzero element
of V is uniquely either bi or bi+bj (i\textless j); the five singles and
ten pairs are distinct by the unique relation sum B=0. Every pair is
forbidden as an additional point of S, so S∩V=B.

Write S outside V using its three nonzero quotient cosets A,C,E in
\(\mathbb F_2^{6}\)/V. Within each coset the difference of two labels
cannot be in B. Translating a coset's label set to contain zero, all
other labels are pairs ij=bi+bj, and two such pairs must intersect: the
sum of disjoint pairs is the remaining single. A pairwise intersecting
family of 2-subsets is either a star (at most four edges) or contained
in a triangle (at most three). Indeed two intersecting edges ab,ac force
every other edge either to contain a or to be bc; if bc occurs no
further edge is possible. Therefore each coset holds at most five
points. Total sum zero implies the three outside counts have equal
parity in the 2-dimensional quotient; they sum to 12, hence they are all
even and must all be four.

Let B' be a disjoint zero-sum five-set. It has odd counts in each of the
three nonzero cosets, necessarily (3,1,1) up to relabeling. Label C and
E so their B' singleton labels are both zero: choose those singleton
vectors as representatives of C and E, and their sum as representative
of A. This is a linear choice of complement; C+E has quotient A, and in
labels the cap condition is (C+E)∩A=empty. The three B' labels in A sum
to zero and cannot include 0 (since 0 belongs to both C and E). A
zero-sum triple in A has each of its three pairwise differences outside
B, and each difference is the third label. Thus all three are pairs. A
zero-sum triple of pairs must form a triangle: two distinct intersecting
pairs have symmetric difference the third, while disjoint pairs sum to a
single. Relabel B to make this triple 12,13,23.

The fourth label x in A is neither zero (forbidden by C+E) nor a
distinct pair: to avoid a difference in B it would have to intersect
every edge of the triangle, which is impossible for a different pair. If
it is a single, it must be b4 or b5 (b1,b2,b3 each differ from an
incident edge by a single). By symmetry take x=b4. Thus sum A=b4.

Each of C,E consists of zero and three mutually intersecting pairs, none
in \{12,13,23\} (because zero is in the other set). A triangle of pairs
sums to zero, a 3-edge star sums to the single omitted from its four
indices. The total sum of all 12 outside points is zero, so sum C + sum
E = b4. Two distinct singles sum to a pair, two identical singles
cancel. Therefore one of C,E is a triangle and the other is a star
missing index 4. The triangle cannot use an edge within \{1,2,3\}, so it
has indices \{i,4,5\} for some i in \{1,2,3\}. The star uses exactly
\{1,2,3,5\}; its centre must be 5 to avoid the forbidden edges.
Consequently the triangle contains i5 and the star contains j5 for j≠i
in \{1,2,3\}. Their sum ij belongs to A, a contradiction. QED.

The single-block restriction is the established self-complementary-code
problem; Pashinska-Gadzheva, Bouyukliev and Bakoev (2023), Tables 1--3,
give matching finite single-block optima \cite{Pashinska2023} at lengths
9--20. The mixed prescribed-block condition is stronger than mere
self-complementarity. Appendix A's elementary obstruction does not rely
on a previously enumerated classification.

\subsection{Appendix B.
Reproducibility}\label{appendix-b.-reproducibility}

The proof uses only its explicit base tables, the balanced-tile
construction and the stated lower-bound arguments. To verify Appendix C:
decode each displayed block in base 16, compare sorted sizes with the
size list, XOR the members of each block, assert pairwise disjointness,
and compare the union with \{2\^{}k b+x : b in \{1,2,4,8,15\},
0\textless=x\textless2\^{}k\}. Verify sum-freeness by checking that no
XOR of two distinct points belongs to the union. Enumerating a,b,c,d
with 4a+5b+6c+7d=5*2\^{}k and b+d\textgreater0 gives four patterns for
k=2 and 23 for k=3; all 27 displayed certificates passed this
independent check. For the five small witnesses additionally compute the
rank by binary elimination. All five passed, as did the four displayed
balanced-tile templates. The accompanying standard-library Python
verifier and SHA-256 manifest are supplied as ancillary material. These
are finite exact checks of the printed objects, rather than independent
human review.

\subsection{Appendix C. Complete finite base
certificates}\label{appendix-c.-complete-finite-base-certificates}

These are 27 explicit finite witnesses. For k=2,3, encode (b,x) as
integer 2\^{}k b+x; all displayed integers in the final column are
hexadecimal, not decimal. Semicolons separate blocks. Every row covers B
× \(\mathbb F_2^{k}\) exactly once. The XOR of each block is zero. The
complete list of required size multisets follows by enumerating
nonnegative a,b,c,d with 4a+5b+6c+7d=5*2\^{}k and b+d\textgreater0. The
all-even cases use the quartet argument in the lemma. These certificates
are finite explicit existence proofs, not a claim of novelty or a proof
of the general induction. The verification procedure is given in
Appendix B.

\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.0727}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2182}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.7091}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
k
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Sizes (decimal)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Blocks (hexadecimal)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
2 & 4,4,5,7 & 04 07 21 22; 08 09 3c 3d; 06 0a 12 20 3e; 05 0b 10 11 13
23 3f \\
2 & 4,5,5,6 & 04 06 20 22; 05 0a 11 21 3f; 07 09 13 23 3e; 08 0b 10 12
3c 3d \\
2 & 5,5,5,5 & 04 08 13 21 3e; 05 09 10 20 3c; 06 0b 11 23 3f; 07 0a 12
22 3d \\
2 & 6,7,7 & 06 07 21 22 3d 3f; 04 08 10 11 12 23 3c; 05 09 0a 0b 13 20
3e \\
3 & 4,4,4,4,4,4,4,5,7 & 08 0a 44 46; 09 0f 10 16; 0c 0e 20 22; 11 12 7d
7e; 21 26 7b 7c; 24 27 79 7a; 40 41 42 43; 0b 17 23 47 78; 0d 13 14 15
25 45 7f \\
3 & 4,4,4,4,4,4,5,5,6 & 08 0a 40 42; 0b 0e 41 44; 0d 0f 7d 7f; 11 14 20
25; 24 26 7c 7e; 46 47 78 79; 09 13 22 43 7b; 0c 12 21 45 7a; 10 15 16
17 23 27 \\
3 & 4,4,4,4,4,5,5,5,5 & 08 0e 43 45; 0d 0f 21 23; 10 12 78 7a; 13 17 22
26; 40 47 79 7e; 09 14 24 46 7f; 0a 15 20 44 7b; 0b 11 27 41 7c; 0c 16
25 42 7d \\
3 & 4,4,4,4,4,6,7,7 & 0d 0f 45 47; 10 16 7a 7c; 20 26 7b 7d; 21 24 43
46; 22 25 79 7e; 0a 0b 13 14 42 44; 08 09 0c 11 23 40 7f; 0e 12 15 17 27
41 78 \\
3 & 4,4,4,4,5,5,7,7 & 0b 0d 20 26; 0c 0f 44 47; 10 11 78 79; 13 15 40
46; 09 17 25 41 7a; 0a 14 23 42 7f; 08 12 21 22 27 45 7b; 0e 16 24 43 7c
7d 7e \\
3 & 4,4,4,4,5,6,6,7 & 0a 0e 21 25; 0c 0d 40 41; 15 17 79 7b; 42 46 78
7c; 08 10 22 44 7e; 09 0f 11 16 26 27; 12 14 20 24 7d 7f; 0b 13 23 43 45
47 7a \\
3 & 4,4,4,5,5,5,6,7 & 14 16 45 47; 22 23 26 27; 40 46 7a 7c; 08 13 21 41
7b; 09 12 25 43 7d; 0b 11 20 44 7e; 0a 0e 10 15 78 79; 0c 0d 0f 17 24 42
7f \\
3 & 4,4,4,5,5,6,6,6 & 11 12 14 17; 23 24 41 46; 45 47 79 7b; 09 16 26 44
7d; 0e 10 20 40 7e; 08 0b 13 15 7a 7f; 0a 0d 21 27 42 43; 0c 0f 22 25 78
7c \\
3 & 4,4,4,7,7,7,7 & 09 0d 10 14; 13 16 7b 7e; 44 45 78 79; 08 0b 0c 15
21 47 7c; 0a 11 23 40 41 43 7a; 0e 12 20 24 25 42 7f; 0f 17 22 26 27 46
7d \\
3 & 4,4,5,5,5,5,5,7 & 0a 0c 20 26; 13 17 78 7c; 08 16 24 44 7e; 09 12 21
41 7b; 0b 14 25 45 7f; 0d 11 23 46 79; 0f 15 22 42 7a; 0e 10 27 40 43 47
7d \\
3 & 4,4,5,5,5,5,6,6 & 0b 0e 12 17; 21 25 78 7c; 08 10 23 44 7f; 0a 15 20
41 7e; 0c 16 26 47 7b; 0d 14 24 40 7d; 09 0f 11 13 42 46; 22 27 43 45 79
7a \\
3 & 4,4,5,6,7,7,7 & 08 0c 7b 7f; 13 15 40 46; 0e 10 20 44 7a; 22 24 41
42 78 7d; 09 0b 0f 12 26 45 7c; 0a 14 21 25 27 43 7e; 0d 11 16 17 23 47
79 \\
3 & 4,4,6,6,6,7,7 & 0d 0f 79 7b; 11 17 43 45; 0a 0b 10 14 42 47; 0c 0e
15 16 22 23; 21 25 78 7d 7e 7f; 08 13 26 40 41 46 7a; 09 12 20 24 27 44
7c \\
3 & 4,5,5,5,5,5,5,6 & 14 15 40 41; 08 17 23 44 78; 0a 16 22 43 7d; 0b 11
20 46 7c; 0c 10 25 47 7e; 0d 12 27 42 7a; 0f 13 26 45 7f; 09 0e 21 24 79
7b \\
3 & 4,5,5,5,7,7,7 & 12 16 78 7c; 09 10 20 44 7d; 0b 15 26 41 79; 0d 17
22 46 7e; 08 13 21 23 25 43 7f; 0a 0e 0f 14 24 40 7b; 0c 11 27 42 45 47
7a \\
3 & 4,5,5,6,6,7,7 & 23 27 7b 7f; 09 14 22 43 7c; 0e 13 25 40 78; 08 0d
11 16 45 47; 0b 0f 12 17 20 21; 0a 15 26 42 44 46 79; 0c 10 24 41 7a 7d
7e \\
3 & 4,5,6,6,6,6,7 & 11 13 24 26; 0d 10 22 43 7c; 08 0c 14 15 41 44; 0a
0b 21 23 45 46; 0e 0f 12 16 7b 7e; 20 27 42 47 7d 7f; 09 17 25 40 78 79
7a \\
3 & 5,5,5,5,5,5,5,5 & 08 11 26 40 7f; 09 17 23 44 79; 0a 15 27 42 7a; 0b
14 20 47 78; 0c 16 24 45 7b; 0d 12 22 41 7c; 0e 10 25 46 7d; 0f 13 21 43
7e \\
3 & 5,5,5,5,6,7,7 & 09 13 24 44 7a; 0b 14 21 47 79; 0e 16 25 45 78; 0f
10 23 40 7c; 0a 0d 26 27 7b 7d; 08 11 12 17 22 41 7f; 0c 15 20 42 43 46
7e \\
3 & 5,5,5,6,6,6,7 & 0c 10 27 41 7a; 0d 15 21 44 7d; 0e 12 20 45 79; 0a
0f 16 17 78 7c; 13 14 25 26 7b 7f; 23 24 40 42 43 46; 08 09 0b 11 22 47
7e \\
3 & 5,5,6,6,6,6,6 & 09 10 24 41 7c; 0a 16 23 44 7b; 08 0c 20 21 7a 7f;
0b 0f 40 45 78 79; 0d 0e 11 13 14 15; 12 17 22 26 42 43; 25 27 46 47 7d
7e \\
3 & 5,7,7,7,7,7 & 0e 11 24 42 79; 08 0d 0f 15 27 44 7c; 09 17 22 40 41
47 7a; 0a 10 13 14 20 45 78; 0b 12 23 46 7d 7e 7f; 0c 16 21 25 26 43
7b \\
3 & 6,6,7,7,7,7 & 08 09 0d 0f 21 22; 14 15 41 42 7c 7e; 0a 13 25 45 46
47 78; 0b 16 20 26 27 43 7f; 0c 17 23 40 79 7a 7b; 0e 10 11 12 24 44
7d \\
\end{longtable}

\subsection{Appendix D. Alternative lower-bound
proof}\label{appendix-d.-alternative-lower-bound-proof}

Scope: existing Theorem 4 only. The argument below uses Kneser's
classical sumset theorem and elementary geometry instead of the
specialized Davydov--Tombak periodicity theorem. No new classification
or chronological priority is claimed. The classical nonaffine bound and
five-coset extremal cap are credited to their established authors.

\subsubsection{A. Existence of a five-circuit at density \textgreater{}
1/4}\label{a.-existence-of-a-five-circuit-at-density-14}

Let S be a nonempty sum-free subset of G=\(\mathbb F_2^{r}\), not
contained in an affine hyperplane avoiding zero, and suppose
\textbar S\textbar\textgreater\textbar G\textbar/4. If S has no zero-sum
five-set, then 2S and 3S are disjoint (here sums permit repeated
elements). Indeed, equality of a two-term and three-term sum produces
five terms summing to zero; cancel repeated elements in pairs to obtain
a distinct odd zero-sum subset of size 1, 3 or 5. All are excluded. For
any a in S, a+2S is contained in 3S, so
\textbar2S\textbar\textless=\textbar G\textbar/2.

Let H be the stabilizer of 2S and A the image of S in G/H, of order
q=\textbar G/H\textbar. Kneser's addition theorem gives
\textbar2A\textbar=\textbar2S\textbar/\textbar H\textbar\textgreater=2\textbar A\textbar-1.
Also
\textbar A\textbar\textgreater=\textbar S\textbar/\textbar H\textbar\textgreater q/4,
and \textbar2A\textbar\textless=q/2. If q\textgreater=4 (a power of
two), the integer inequality \textbar A\textbar\textgreater=q/4+1
contradicts 2\textbar A\textbar-1\textless=q/2. The case q=1 is
impossible because 2A is nonempty; hence q=2 and \textbar A\textbar=1.
As 2S is H-saturated and disjoint from S, the singleton A is nonzero.
Therefore S lies in the nonzero coset of an index-two subgroup, a
contradiction. A zero-sum five-set B exists. It is a circuit: any proper
nonempty zero-sum subset would, together with its complement in B,
contradict the exclusion of zero, equal elements and zero-sum triples.
Thus its span V has dimension four.

\subsubsection{B. Fiber geometry and the ordinary lower
bound}\label{b.-fiber-geometry-and-the-ordinary-lower-bound}

Choose a linear complement Q of V, and write S\_x=\{v in V: v+x in S\}
for x in Q. Identify V with \(\mathbb F_2^{4}\) in coordinates where
B=\{1,2,4,8,15\}. The nonzero points in V are the five singles and ten
distinct pair sums of B, so S\_0=B. No difference between distinct
members of a fiber lies in B. Translate any nonempty fiber to include
zero. All other points are pair sums of B; their corresponding
two-subsets intersect pairwise, since disjoint pairs differ by the fifth
single. Such a family is a star or a triangle (the elementary argument
is in Section 5). Consequently each fiber has at most five points; a
full fiber is a translate B+t\_x, as a full four-edge star with zero
gives B+b\_i. A full fiber has a unique t\_x: a nonzero translation
cannot fix an odd-size set. Also V(B+B)=B, and distinct translates of B
meet in zero or two points, by the unique representation of every
nonzero pair sum.

It follows that \textbar S\textbar\textless=5*2\^{}(r-4). For nonaffine
S of density at most 1/4 this bound holds immediately (and a nonaffine
cap requires r\textgreater=4 by the odd-circuit argument in Section 5).
Thus the classical nonaffine bound follows without using specialized
maximal-cap periodicity. For full fibers x,y with x+y nonzero, the
sum-free condition yields S\_(x+y)⊆B+t\_x+t\_y. This also holds for x=y,
since S\_0=B and t\_x+t\_x=0. In particular for x,y,x+y all full,
t\_(x+y)=t\_x+t\_y, with t\_0=0.

\subsubsection{C. Near-capacity zero-sum
obstruction}\label{c.-near-capacity-zero-sum-obstruction}

Assume S is a nonaffine sum-free subset of \(\mathbb F_2^{r}\) with
\textbar S\textbar=5N-j, N=2\^{}k, r=k+4, k\textgreater=2 and j=1,2, or
k\textgreater=3 and j=3, and that the sum of S is zero. The density is
\textgreater1/4, so A--B apply. Put d\_x=5-\textbar S\_x\textbar; d\_0=0
and sum d\_x=j. Projection of the total sum to Q gives sum\_x (d\_x mod
2)x=0, because the sum of all points of Q is zero for k\textgreater=2
and the reference multiplicity is five. Thus j=1 is impossible. For j=2
exactly one nonzero fiber has deficit two; two distinct deficit-one
fibers would give a nonzero projected sum. For j=3 the only possibility
is three distinct nonzero deficit-one fibers whose indices are a,b,a+b
(all other deficit patterns leave a single nonzero index with odd
deficit). Let F be the set of full indices. In the surviving cases every
fiber has at least three points, and F has more than half of Q.
Therefore every x∈Q is a sum of two full indices. Any two
representations of x as a sum of full indices yield the same t-sum,
because S\_x lies in both associated translates of B, whose intersection
otherwise has size at most two.

Define T(x)=t\_u+t\_v for any u,v∈F with u+v=x. This is well-defined and
extends t on F (take u=0). In fact the proof that T is additive only
needs \textbar F\textbar\textgreater2\textbar Q\textbar/3: for any x,y
choose z with z,z+x,z+x+y all in F, using the union bound on their three
excluded translates. Then
T(x)+T(y)=(t\_z+t\_(z+x))+(t\_(z+x)+t\_(z+x+y))=T(x+y). This covers j=2
for k\textgreater=2, and j=3 for k\textgreater=4. For j=3,k=3, let
U=\{0,a,b,a+b\}, and choose u outside U. Then F=\{0\}∪(u+U). Consistency
of the equal-sum pairs (u,u+a) and (u+b,u+a+b) implies that the four
t-values on u+U sum to zero. Consequently w↦t\_(u+w)+t\_u is linear on
the two-dimensional space U (zero at 0 and the sum relation for its
three nonzero points). Extend it linearly to Q by setting the value at u
to t\_u. This extension agrees with t on F and hence, by the full-pair
formula, equals T. Thus T is linear in all claimed cases.

All fibers are contained in B+T(x), so S is contained in the full
five-coset cap P=\{(b+T(x),x): b∈B,x∈Q\}. The linear shear of B×Q has
zero total sum (each fiber contribution is (T(x),x) because sum B=0; sum
of x is zero, and T is linear). Since S also sums to zero, the omitted j
distinct points must sum to zero. The cap P contains neither zero nor
any zero-sum triple and no distinct pair can sum to zero. This is
impossible for j=2,3. This proves the near-capacity obstructions for all
n\textgreater20 and for n=18,19 at r=6. It does not assert the
obstruction for j=3,k=2 (n=17); that length has the partition-sensitive
proof in Appendix A.

\subsubsection{D. Dependency and
verification}\label{d.-dependency-and-verification}

The alternative route A--C uses the standard Kneser addition theorem
rather than the maximal-cap periodicity theorem. The primary route uses
Appendix E in place of A, and then B--C unchanged; it requires neither
theorem as a black-box dependency. Kneser (1953), Math. Z. 58, 459--484,
\url{https://doi.org/10.1007/BF01174162} ; Matt DeVos (14 March 2013), A
short proof of Kneser's addition theorem for abelian groups,
\url{https://arxiv.org/abs/1303.3539} . See \cite{Kneser1953} and
\cite{DeVos2013}. Davydov--Tombak (1989),
\url{https://www.mathnet.ru/eng/ppi669} and Reiher (20 March 2025),
\url{https://doi.org/10.1112/blms.70043} remain the attribution for the
classical results. The present alternative proves only the bounds used
here, not the full classical periodicity theorem.

\subsection{Appendix E. Elementary shortest-odd-circuit proof and
attribution}\label{appendix-e.-elementary-shortest-odd-circuit-proof-and-attribution}

Geelen (2014), Theorem 3.1, proves the general bound used here. His
published proof (pp.~4--5) has been checked and gives the same essential
argument via binary matroid contraction. The following coordinate
version was independently derived before finding that source and is
credited as a proof of an established result, not claimed as original.
It replaces Appendix D A (Kneser) and independently supplies the
ordinary lower bound; Appendix D B--C remains applicable without
changes.

Let S be sum-free, nonaffine, with shortest odd zero-sum subset B of
length g\textgreater=5. B is a circuit: deleting a proper even
dependence leaves a shorter odd dependence, and a proper odd dependence
is excluded directly. Its span V has dimension g-1. Every vector in V
has a unique even-subset representation in B, since the only nontrivial
dependence is all of B and g is odd. If distinct x,y in one coset of V
belong to S, their difference d has a nonempty even representation E. If
\textbar E\textbar\textgreater=4, the complement B ∖ E represents the
same d with odd length \textless=g-4. Appending x,y yields an odd
zero-sum multiset of length \textless=g-2. Cancel duplicates in pairs: a
nonempty odd zero-sum subset of S shorter than g remains, contradiction.
Hence every such difference is represented by a pair. Translate a
nonempty fiber to include zero. Its nonzero labels are distinct
two-subsets of B, and they must intersect pairwise since otherwise their
difference has an even representation of size four. A pairwise
intersecting family is contained in a star or triangle: for ab,ac, an
edge avoiding a must be bc; any edge intersecting all three lies in that
triangle. The family has at most g-1 members for g\textgreater=5. Each
coset therefore holds at most g elements and \textbar S\textbar{}
\textless= g*2\^{}(r-g+1). For g\textgreater=7 this density is
\textless=7/64, strictly below 1/4 (the function decreases on odd
integers g\textgreater=5). Thus the dense nonaffine S needed in Appendix
D has a five-circuit, without invoking Kneser. Also g=5 gives the
classical 5/16 bound; the rest of D B--C proves the particular
near-capacity obstructions. No new restriction on allowable block sizes
or new classification follows.

Reference \cite{Geelen2014}: J. Geelen, \emph{A geometric version of the
Andrásfai--Erdős--Sós Theorem}, Advances in Applied Mathematics 59
(2014), 1--7, \url{https://doi.org/10.1016/j.aam.2014.02.002} ;
\url{https://arxiv.org/abs/1401.5769} . Versteegen
\cite{Versteegen2024}, Theorem 1.2,
\url{https://doi.org/10.1093/qmath/haae042} , also credits the classical
binary threshold to Davydov--Tombak and Clark--Pedersen. The
accompanying Python verifier checks five odd circuit lengths; it is not
a substitute for the analytic proof. Thus the lower-bound proof of
Theorem 4 can be read using elementary arguments only (Appendices E, D
B--C, A and the small-length arguments); the upper construction remains
unchanged.

\subsection{AI assistance and review
status}\label{ai-assistance-and-review-status}

ChatGPT assisted with mathematical derivation, computational
verification, literature retrieval, counterexample search and manuscript
preparation. The text is primarily AI-generated. The author has not
independently checked and understood the mathematical proofs in full; no
external peer review has taken place. No priority or
proprietary-computation performance claim is made.

\end{document}